\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,margin=1.02in]{geometry}
\usepackage[nomath]{lmodern}
\usepackage{amsmath,amssymb,booktabs,tikz,xcolor,microtype,hyperref}
\definecolor{ink}{RGB}{22,65,102}
\definecolor{accent}{RGB}{186,75,30}
\hypersetup{pdftitle={Newton's Annuity Error Bounds Are Provably False},
pdfauthor={C. M. Hong},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\ifdefined\pdfgentounicode
\input glyphtounicode
\fi
\newtheorem{theorem}{Theorem}[section]
\colorlet{sea}{ink}
\colorlet{clay}{accent}
\newcommand{\np}[2]{\href{https://www.newtonproject.ox.ac.uk/view/texts/#1/#2}{#2}}
\title[Newton's annuity error bounds]{Newton's Annuity Error Bounds Are Provably False}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\thanks{Paper and Lean archive at \url{https://doi.org/10.5281/zenodo.25693371}}
\begin{document}
\begin{abstract}
Newton's 1670 rule estimates the yield of a 31-year annuity. With the numerator coefficient fixed at 6, the integers 100 and 50 uniquely minimise the worst absolute error over yields from 0 to 16\%. Yet the error reaches 14.86 old pence per \pounds100 against Newton's allowance of threepence. We prove that no choice of fixed coefficients in this family can achieve that accuracy for a 31-year annuity. Even with real coefficients, the worst error exceeds 9.56 pence. If all three integers can vary, $(5,83,41)$ improves the rule. Every improvement requires at least one coefficient of magnitude 83 or more. For $n$ annual payments, a single pair of real coefficients achieves threepence throughout the same interval if and only if $1\le n\le14$. Lean verifies the integer classification, the term threshold and the numerical enclosures.
\end{abstract}
\maketitle

\section{How good were Newton's integers?}
On 6 February 1669/70 Isaac Newton answered an inverse problem posed by John Collins. A buyer pays $A$ for 31 annual payments of $B$. What yield does the price imply? Newton supplied a shortcut, a worked example and an equation for checking the result \cite{r1}. He called the shortcut \textquotedblleft not exact\textquotedblright\ but expected it \textquotedblleft never to faile above $2^{\rm d}$ or $3^{\rm d}$ at the most\textquotedblright\ up to 16\%. We test the larger allowance.

Write $x=1+r$ for the gross annual return. For $n$ payments in arrears set
\begin{equation}\label{price}
 p=A/B=P_n(x)=\sum_{j=1}^n x^{-j},\qquad L=\ln(n/p),\qquad m=\log_{10}(n/p).
\end{equation}
For $r>0$, $p=(1-x^{-n})/r$, while $P_n(1)=n$. Newton's rule takes $n=31$ and $(k,a,b)=(6,100,50)$ in
\begin{equation}\label{rule}
 \log_{10}(1+\widehat r)=\frac{km}{a-bm},\qquad
 E=24000(\widehat r-r),\qquad M=\sup_{0\le r\le0.16}|E|.
\end{equation}
A pound contained 240 pence, so $E$ is the signed annual interest error in old pence per \pounds100. We evaluate the formula before rounding. For integer rules, $k$ is positive and $a-bm$ must be positive throughout the interval.

\begin{theorem}\label{best}
For $n=31$ and $k=6$, precisely two integer pairs have $M\le17$. Newton's is uniquely best and $(99,48)$ is uniquely second.
\end{theorem}
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Rule & $(k,a,b)$ & Worst error in pence\\
\midrule
Newton & $(6,100,50)$ & $14.86276<M\le14.86277$\\
Runner-up & $(6,99,48)$ & $16.44360<M\le16.44361$\\
\bottomrule
\end{tabular}
\end{center}
The restriction on $k$ matters. Newton's formula reduces to $(3,50,25)$. What happens if one can choose all three integers?

\begin{theorem}\label{size}
For $n=31$, among integer rules with $k\le6$ or $a\le83$, exactly three triples have $M\le16$. They are $(3,50,25)$, $(6,100,50)$ and $(5,83,41)$. For the last, $11.85472<M\le11.86$. Thus 83 is the smallest constant term $a$ permitting strict improvement. It is also the smallest possible $\max(k,|a|,|b|)$ for an improvement.
\end{theorem}
The worst error falls by more than 20\%. The restrictions on the integers are modern. Optimality under these restrictions makes no assumption about how Newton chose his coefficients.

\section{Three necessary tests for the integers}
\begin{proof}[Proof of Theorems \ref{best} and \ref{size}]
Write $U=6a/k$, $V=6b/k$ and $D=U-Vm$. Then $1+\widehat r=\exp(6L/D)$. If $|E|\le q$ and $x-q/24000>1$, taking logarithms gives
\begin{equation}\label{bands}
 \frac{6L}{\ln(x+q/24000)}\le D\le\frac{6L}{\ln(x-q/24000)}.
\end{equation}
The following outward bounds keep just the needed sides of \eqref{bands}. Section~\ref{cert} gives the arithmetic behind these and the uniform bounds.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Yield & $m$ & $D$ for $q=17$ & $D$ for $q=16$\\
\midrule
$3\%$ & $[0.19032,0.19033]$ & $\le91.075$ & $\le90.948$\\
$10\%$ & $[0.51459,0.51460]$ & $\ge74.092$ & $\ge74.121$\\
$16\%$ & $[0.69986,0.69987]$ & $[64.879,65.416]$ & $[64.894,65.400]$\\
\bottomrule
\end{tabular}
\end{center}
For $q=17$ the last two rows force $V>0$. Subtracting the last row from the other two gives
\[
 46<\frac{74.092-65.416}{0.69987-0.51459}\le V
 \le\frac{91.075-64.879}{0.69986-0.19033}<52.
\]
The last and first rows now give $97<U<101$. For $k=6$ this leaves $a=98,99,100$. The last row allows only $(98,47),(99,48),(100,50)$. At 10\% the first of these gives $D\le98-47(0.51459)<74.092$.

For $q=16$ the same subtraction gives $47<V<52$ and $97<U<101$. Since $k>0$, these bounds imply $a>b>k>0$. Hence every triple with $M\le16$ has height $\max(k,|a|,|b|)=a$. If $a\le83$, then $97k<6a\le498$, so $k\le5$. It therefore suffices in both cases of Theorem~\ref{size} to run through $1\le k\le6$. For each integer $a,b$ with $97k<6a<101k$ and $47k<6b<52k$, retain just those with
\[
 64.894k+6(0.69986)b\le6a\le65.400k+6(0.69987)b.
\]
This leaves the three stated triples. For the lower bounds on $M$, evaluate Newton's rule at $12.71340693\%$, the runner-up at $16\%$ and the improvement at $11.485\%$. The full-interval upper bounds in Section~\ref{cert} prove the converses.
\end{proof}

\section{When threepence is possible}\label{term}
De Morgan suggested that Newton might have adjusted the coefficients to improve the result at higher rates \cite[p.~65]{r4}. Allow arbitrary real coefficients, fixed across yields but chosen afresh for each term. Absorbing the numerator and the log base gives
\begin{equation}\label{real}
 G(x)=\exp\left(\frac{L}{\alpha-\beta L}\right),\qquad
 E=24000(G(x)-x),\qquad \mu_n=\inf_{\alpha,\beta} M .
\end{equation}
Here the infimum uses denominators positive on $[1,1.16]$. Newton's coefficients are $\alpha=100/6$, $\beta=50/(6\ln10)$.

\begin{theorem}\label{cut}
For a positive integer $n$, there exists a pair in \eqref{real} with $M\le3$ if and only if $n\le14$. The pairs below certify the upper bounds. All decimals specifying pairs are exact.
\end{theorem}
\begin{center}
\begin{tabular}{@{}crrc@{}}
\toprule
$n$ & $\alpha$ & $\beta$ & Certified interval for $\mu_n$ (pence)\\
\midrule
14 & 7.5709163940 & 1.3097004091 & $[2.97517,2.97518]$\\
15 & 8.0863648943 & 1.4275730881 & $[3.37591,3.37592]$\\
31 & 16.56425082 & 3.52552277 & $[9.5624205,9.56243]$\\
\bottomrule
\end{tabular}
\end{center}
Fourteen years is the last term for which the promise can hold. For each longer term even a fresh choice of coefficients in \eqref{real} fails. The displayed pairs certify upper bounds without claiming to attain the infima. The lower bounds require the rule to be defined only at the three test yields in each case.
\begin{center}\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=.80cm,y=.075cm,every node/.style={font=\small}]
\fill[sea!9] (0,-3) rectangle (16,3);
\draw[gray!70] (0,-16)--(0,17) (0,0)--(16,0);
\foreach \x in {0,2,...,16}{\draw[gray] (\x,-15)--(\x,-16) node[below]{\x};}
\foreach \y in {-10,0,10}{\draw[gray] (-.09,\y) node[left]{\y}--(0,\y);}
\draw[dotted,gray] (0,-9.56242)--(16,-9.56242) (0,9.56242)--(16,9.56242);
\begin{scope}[densely dashed]\draw[sea,very thick] plot coordinates {
(0.000000,0.000000)
(0.050000,-0.474518)
(0.100000,-0.938135)
(0.150000,-1.390941)
(0.200000,-1.833031)
(0.250000,-2.264496)
(0.300000,-2.685428)
(0.350000,-3.095922)
(0.400000,-3.496069)
(0.450000,-3.885962)
(0.500000,-4.265694)
(0.550000,-4.635359)
(0.600000,-4.995048)
(0.650000,-5.344856)
(0.700000,-5.684876)
(0.750000,-6.015199)
(0.800000,-6.335921)
(0.850000,-6.647132)
(0.900000,-6.948928)
(0.950000,-7.241400)
(1.000000,-7.524643)
(1.050000,-7.798748)
(1.100000,-8.063809)
(1.150000,-8.319919)
(1.200000,-8.567172)
(1.250000,-8.805659)
(1.300000,-9.035473)
(1.350000,-9.256708)
(1.400000,-9.469456)
(1.450000,-9.673809)
(1.500000,-9.869861)
(1.550000,-10.057703)
(1.600000,-10.237428)
(1.650000,-10.409127)
(1.700000,-10.572894)
(1.750000,-10.728819)
(1.800000,-10.876994)
(1.850000,-11.017512)
(1.900000,-11.150464)
(1.950000,-11.275940)
(2.000000,-11.394032)
(2.050000,-11.504832)
(2.100000,-11.608429)
(2.150000,-11.704915)
(2.200000,-11.794379)
(2.250000,-11.876913)
(2.300000,-11.952605)
(2.350000,-12.021546)
(2.400000,-12.083826)
(2.450000,-12.139533)
(2.500000,-12.188757)
(2.550000,-12.231587)
(2.600000,-12.268111)
(2.650000,-12.298417)
(2.700000,-12.322595)
(2.750000,-12.340731)
(2.800000,-12.352912)
(2.850000,-12.359228)
(2.900000,-12.359764)
(2.950000,-12.354607)
(3.000000,-12.343843)
(3.050000,-12.327560)
(3.100000,-12.305842)
(3.150000,-12.278774)
(3.200000,-12.246444)
(3.250000,-12.208934)
(3.300000,-12.166330)
(3.350000,-12.118716)
(3.400000,-12.066176)
(3.450000,-12.008793)
(3.500000,-11.946650)
(3.550000,-11.879831)
(3.600000,-11.808418)
(3.650000,-11.732493)
(3.700000,-11.652137)
(3.750000,-11.567432)
(3.800000,-11.478460)
(3.850000,-11.385300)
(3.900000,-11.288033)
(3.950000,-11.186739)
(4.000000,-11.081497)
(4.050000,-10.972386)
(4.100000,-10.859485)
(4.150000,-10.742872)
(4.200000,-10.622626)
(4.250000,-10.498822)
(4.300000,-10.371540)
(4.350000,-10.240854)
(4.400000,-10.106841)
(4.450000,-9.969577)
(4.500000,-9.829137)
(4.550000,-9.685596)
(4.600000,-9.539029)
(4.650000,-9.389509)
(4.700000,-9.237110)
(4.750000,-9.081905)
(4.800000,-8.923966)
(4.850000,-8.763367)
(4.900000,-8.600177)
(4.950000,-8.434470)
(5.000000,-8.266315)
(5.050000,-8.095783)
(5.100000,-7.922944)
(5.150000,-7.747867)
(5.200000,-7.570621)
(5.250000,-7.391274)
(5.300000,-7.209895)
(5.350000,-7.026550)
(5.400000,-6.841308)
(5.450000,-6.654234)
(5.500000,-6.465394)
(5.550000,-6.274855)
(5.600000,-6.082680)
(5.650000,-5.888936)
(5.700000,-5.693684)
(5.750000,-5.496990)
(5.800000,-5.298917)
(5.850000,-5.099526)
(5.900000,-4.898880)
(5.950000,-4.697041)
(6.000000,-4.494070)
(6.050000,-4.290026)
(6.100000,-4.084972)
(6.150000,-3.878964)
(6.200000,-3.672064)
(6.250000,-3.464330)
(6.300000,-3.255819)
(6.350000,-3.046589)
(6.400000,-2.836697)
(6.450000,-2.626200)
(6.500000,-2.415154)
(6.550000,-2.203613)
(6.600000,-1.991635)
(6.650000,-1.779271)
(6.700000,-1.566578)
(6.750000,-1.353608)
(6.800000,-1.140414)
(6.850000,-0.927048)
(6.900000,-0.713563)
(6.950000,-0.500010)
(7.000000,-0.286440)
(7.050000,-0.072903)
(7.100000,0.140551)
(7.150000,0.353872)
(7.200000,0.567012)
(7.250000,0.779921)
(7.300000,0.992553)
(7.350000,1.204860)
(7.400000,1.416796)
(7.450000,1.628312)
(7.500000,1.839365)
(7.550000,2.049909)
(7.600000,2.259898)
(7.650000,2.469288)
(7.700000,2.678037)
(7.750000,2.886099)
(7.800000,3.093433)
(7.850000,3.299996)
(7.900000,3.505747)
(7.950000,3.710643)
(8.000000,3.914645)
(8.050000,4.117712)
(8.100000,4.319803)
(8.150000,4.520881)
(8.200000,4.720905)
(8.250000,4.919838)
(8.300000,5.117641)
(8.350000,5.314278)
(8.400000,5.509710)
(8.450000,5.703903)
(8.500000,5.896820)
(8.550000,6.088425)
(8.600000,6.278684)
(8.650000,6.467562)
(8.700000,6.655024)
(8.750000,6.841039)
(8.800000,7.025571)
(8.850000,7.208590)
(8.900000,7.390062)
(8.950000,7.569956)
(9.000000,7.748240)
(9.050000,7.924885)
(9.100000,8.099860)
(9.150000,8.273134)
(9.200000,8.444679)
(9.250000,8.614465)
(9.300000,8.782465)
(9.350000,8.948650)
(9.400000,9.112992)
(9.450000,9.275465)
(9.500000,9.436041)
(9.550000,9.594695)
(9.600000,9.751401)
(9.650000,9.906133)
(9.700000,10.058867)
(9.750000,10.209577)
(9.800000,10.358240)
(9.850000,10.504833)
(9.900000,10.649331)
(9.950000,10.791713)
(10.000000,10.931956)
(10.050000,11.070037)
(10.100000,11.205936)
(10.150000,11.339631)
(10.200000,11.471102)
(10.250000,11.600328)
(10.300000,11.727289)
(10.350000,11.851966)
(10.400000,11.974339)
(10.450000,12.094391)
(10.500000,12.212103)
(10.550000,12.327456)
(10.600000,12.440433)
(10.650000,12.551018)
(10.700000,12.659193)
(10.750000,12.764942)
(10.800000,12.868249)
(10.850000,12.969099)
(10.900000,13.067475)
(10.950000,13.163364)
(11.000000,13.256751)
(11.050000,13.347622)
(11.100000,13.435962)
(11.150000,13.521760)
(11.200000,13.605000)
(11.250000,13.685672)
(11.300000,13.763761)
(11.350000,13.839258)
(11.400000,13.912149)
(11.450000,13.982424)
(11.500000,14.050071)
(11.550000,14.115080)
(11.600000,14.177441)
(11.650000,14.237144)
(11.700000,14.294179)
(11.750000,14.348537)
(11.800000,14.400209)
(11.850000,14.449186)
(11.900000,14.495460)
(11.950000,14.539024)
(12.000000,14.579868)
(12.050000,14.617987)
(12.100000,14.653373)
(12.150000,14.686018)
(12.200000,14.715918)
(12.250000,14.743065)
(12.300000,14.767454)
(12.350000,14.789079)
(12.400000,14.807936)
(12.450000,14.824018)
(12.500000,14.837322)
(12.550000,14.847843)
(12.600000,14.855577)
(12.650000,14.860519)
(12.700000,14.862668)
(12.750000,14.862019)
(12.800000,14.858569)
(12.850000,14.852316)
(12.900000,14.843257)
(12.950000,14.831391)
(13.000000,14.816714)
(13.050000,14.799226)
(13.100000,14.778925)
(13.150000,14.755810)
(13.200000,14.729880)
(13.250000,14.701134)
(13.300000,14.669573)
(13.350000,14.635195)
(13.400000,14.598002)
(13.450000,14.557992)
(13.500000,14.515168)
(13.550000,14.469529)
(13.600000,14.421078)
(13.650000,14.369814)
(13.700000,14.315740)
(13.750000,14.258857)
(13.800000,14.199167)
(13.850000,14.136673)
(13.900000,14.071377)
(13.950000,14.003281)
(14.000000,13.932388)
(14.050000,13.858702)
(14.100000,13.782225)
(14.150000,13.702961)
(14.200000,13.620914)
(14.250000,13.536087)
(14.300000,13.448485)
(14.350000,13.358112)
(14.400000,13.264972)
(14.450000,13.169070)
(14.500000,13.070411)
(14.550000,12.969000)
(14.600000,12.864842)
(14.650000,12.757942)
(14.700000,12.648306)
(14.750000,12.535940)
(14.800000,12.420849)
(14.850000,12.303041)
(14.900000,12.182520)
(14.950000,12.059294)
(15.000000,11.933369)
(15.050000,11.804752)
(15.100000,11.673450)
(15.150000,11.539470)
(15.200000,11.402819)
(15.250000,11.263505)
(15.300000,11.121536)
(15.350000,10.976919)
(15.400000,10.829661)
(15.450000,10.679772)
(15.500000,10.527259)
(15.550000,10.372130)
(15.600000,10.214395)
(15.650000,10.054062)
(15.700000,9.891139)
(15.750000,9.725635)
(15.800000,9.557560)
(15.850000,9.386923)
(15.900000,9.213733)
(15.950000,9.038000)
(16.000000,8.859732)
};\end{scope}
\draw[clay,very thick] plot coordinates {
(0.000000,0.000000)
(0.050000,-0.403639)
(0.100000,-0.797076)
(0.150000,-1.180405)
(0.200000,-1.553722)
(0.250000,-1.917121)
(0.300000,-2.270698)
(0.350000,-2.614547)
(0.400000,-2.948766)
(0.450000,-3.273447)
(0.500000,-3.588689)
(0.550000,-3.894584)
(0.600000,-4.191230)
(0.650000,-4.478721)
(0.700000,-4.757154)
(0.750000,-5.026623)
(0.800000,-5.287224)
(0.850000,-5.539052)
(0.900000,-5.782204)
(0.950000,-6.016773)
(1.000000,-6.242857)
(1.050000,-6.460549)
(1.100000,-6.669945)
(1.150000,-6.871141)
(1.200000,-7.064232)
(1.250000,-7.249311)
(1.300000,-7.426476)
(1.350000,-7.595819)
(1.400000,-7.757437)
(1.450000,-7.911423)
(1.500000,-8.057872)
(1.550000,-8.196879)
(1.600000,-8.328537)
(1.650000,-8.452942)
(1.700000,-8.570186)
(1.750000,-8.680363)
(1.800000,-8.783568)
(1.850000,-8.879894)
(1.900000,-8.969434)
(1.950000,-9.052280)
(2.000000,-9.128527)
(2.050000,-9.198266)
(2.100000,-9.261591)
(2.150000,-9.318593)
(2.200000,-9.369365)
(2.250000,-9.413998)
(2.300000,-9.452584)
(2.350000,-9.485215)
(2.400000,-9.511981)
(2.450000,-9.532974)
(2.500000,-9.548284)
(2.550000,-9.558001)
(2.600000,-9.562216)
(2.650000,-9.561018)
(2.700000,-9.554497)
(2.750000,-9.542742)
(2.800000,-9.525842)
(2.850000,-9.503886)
(2.900000,-9.476962)
(2.950000,-9.445158)
(3.000000,-9.408562)
(3.050000,-9.367261)
(3.100000,-9.321342)
(3.150000,-9.270893)
(3.200000,-9.215998)
(3.250000,-9.156745)
(3.300000,-9.093219)
(3.350000,-9.025506)
(3.400000,-8.953690)
(3.450000,-8.877855)
(3.500000,-8.798087)
(3.550000,-8.714469)
(3.600000,-8.627085)
(3.650000,-8.536017)
(3.700000,-8.441348)
(3.750000,-8.343161)
(3.800000,-8.241537)
(3.850000,-8.136559)
(3.900000,-8.028306)
(3.950000,-7.916860)
(4.000000,-7.802301)
(4.050000,-7.684709)
(4.100000,-7.564164)
(4.150000,-7.440743)
(4.200000,-7.314527)
(4.250000,-7.185592)
(4.300000,-7.054017)
(4.350000,-6.919878)
(4.400000,-6.783253)
(4.450000,-6.644219)
(4.500000,-6.502849)
(4.550000,-6.359222)
(4.600000,-6.213410)
(4.650000,-6.065489)
(4.700000,-5.915533)
(4.750000,-5.763616)
(4.800000,-5.609809)
(4.850000,-5.454187)
(4.900000,-5.296821)
(4.950000,-5.137783)
(5.000000,-4.977143)
(5.050000,-4.814974)
(5.100000,-4.651344)
(5.150000,-4.486324)
(5.200000,-4.319983)
(5.250000,-4.152390)
(5.300000,-3.983612)
(5.350000,-3.813718)
(5.400000,-3.642775)
(5.450000,-3.470849)
(5.500000,-3.298007)
(5.550000,-3.124315)
(5.600000,-2.949837)
(5.650000,-2.774639)
(5.700000,-2.598784)
(5.750000,-2.422336)
(5.800000,-2.245359)
(5.850000,-2.067916)
(5.900000,-1.890067)
(5.950000,-1.711875)
(6.000000,-1.533402)
(6.050000,-1.354707)
(6.100000,-1.175850)
(6.150000,-0.996892)
(6.200000,-0.817891)
(6.250000,-0.638906)
(6.300000,-0.459995)
(6.350000,-0.281215)
(6.400000,-0.102623)
(6.450000,0.075724)
(6.500000,0.253771)
(6.550000,0.431461)
(6.600000,0.608741)
(6.650000,0.785556)
(6.700000,0.961852)
(6.750000,1.137576)
(6.800000,1.312675)
(6.850000,1.487097)
(6.900000,1.660790)
(6.950000,1.833703)
(7.000000,2.005786)
(7.050000,2.176987)
(7.100000,2.347258)
(7.150000,2.516549)
(7.200000,2.684813)
(7.250000,2.852000)
(7.300000,3.018063)
(7.350000,3.182956)
(7.400000,3.346632)
(7.450000,3.509044)
(7.500000,3.670148)
(7.550000,3.829898)
(7.600000,3.988250)
(7.650000,4.145160)
(7.700000,4.300585)
(7.750000,4.454481)
(7.800000,4.606807)
(7.850000,4.757521)
(7.900000,4.906581)
(7.950000,5.053945)
(8.000000,5.199575)
(8.050000,5.343430)
(8.100000,5.485471)
(8.150000,5.625659)
(8.200000,5.763955)
(8.250000,5.900322)
(8.300000,6.034722)
(8.350000,6.167119)
(8.400000,6.297476)
(8.450000,6.425758)
(8.500000,6.551928)
(8.550000,6.675953)
(8.600000,6.797797)
(8.650000,6.917426)
(8.700000,7.034808)
(8.750000,7.149910)
(8.800000,7.262698)
(8.850000,7.373141)
(8.900000,7.481207)
(8.950000,7.586865)
(9.000000,7.690086)
(9.050000,7.790837)
(9.100000,7.889091)
(9.150000,7.984817)
(9.200000,8.077988)
(9.250000,8.168574)
(9.300000,8.256547)
(9.350000,8.341882)
(9.400000,8.424550)
(9.450000,8.504525)
(9.500000,8.581782)
(9.550000,8.656294)
(9.600000,8.728036)
(9.650000,8.796984)
(9.700000,8.863114)
(9.750000,8.926402)
(9.800000,8.986824)
(9.850000,9.044358)
(9.900000,9.098980)
(9.950000,9.150670)
(10.000000,9.199405)
(10.050000,9.245163)
(10.100000,9.287925)
(10.150000,9.327670)
(10.200000,9.364377)
(10.250000,9.398027)
(10.300000,9.428602)
(10.350000,9.456082)
(10.400000,9.480448)
(10.450000,9.501684)
(10.500000,9.519770)
(10.550000,9.534691)
(10.600000,9.546430)
(10.650000,9.554969)
(10.700000,9.560293)
(10.750000,9.562386)
(10.800000,9.561234)
(10.850000,9.556821)
(10.900000,9.549132)
(10.950000,9.538154)
(11.000000,9.523873)
(11.050000,9.506275)
(11.100000,9.485348)
(11.150000,9.461078)
(11.200000,9.433454)
(11.250000,9.402464)
(11.300000,9.368095)
(11.350000,9.330337)
(11.400000,9.289179)
(11.450000,9.244610)
(11.500000,9.196621)
(11.550000,9.145200)
(11.600000,9.090339)
(11.650000,9.032029)
(11.700000,8.970260)
(11.750000,8.905024)
(11.800000,8.836313)
(11.850000,8.764119)
(11.900000,8.688434)
(11.950000,8.609252)
(12.000000,8.526565)
(12.050000,8.440366)
(12.100000,8.350650)
(12.150000,8.257410)
(12.200000,8.160640)
(12.250000,8.060336)
(12.300000,7.956491)
(12.350000,7.849102)
(12.400000,7.738164)
(12.450000,7.623672)
(12.500000,7.505623)
(12.550000,7.384012)
(12.600000,7.258837)
(12.650000,7.130095)
(12.700000,6.997782)
(12.750000,6.861896)
(12.800000,6.722435)
(12.850000,6.579396)
(12.900000,6.432779)
(12.950000,6.282581)
(13.000000,6.128802)
(13.050000,5.971440)
(13.100000,5.810494)
(13.150000,5.645965)
(13.200000,5.477852)
(13.250000,5.306155)
(13.300000,5.130874)
(13.350000,4.952010)
(13.400000,4.769564)
(13.450000,4.583536)
(13.500000,4.393928)
(13.550000,4.200742)
(13.600000,4.003979)
(13.650000,3.803641)
(13.700000,3.599730)
(13.750000,3.392249)
(13.800000,3.181199)
(13.850000,2.966585)
(13.900000,2.748409)
(13.950000,2.526674)
(14.000000,2.301384)
(14.050000,2.072542)
(14.100000,1.840153)
(14.150000,1.604219)
(14.200000,1.364747)
(14.250000,1.121739)
(14.300000,0.875201)
(14.350000,0.625138)
(14.400000,0.371555)
(14.450000,0.114456)
(14.500000,-0.146152)
(14.550000,-0.410264)
(14.600000,-0.677875)
(14.650000,-0.948978)
(14.700000,-1.223567)
(14.750000,-1.501635)
(14.800000,-1.783177)
(14.850000,-2.068186)
(14.900000,-2.356654)
(14.950000,-2.648575)
(15.000000,-2.943942)
(15.050000,-3.242747)
(15.100000,-3.544983)
(15.150000,-3.850642)
(15.200000,-4.159716)
(15.250000,-4.472197)
(15.300000,-4.788078)
(15.350000,-5.107349)
(15.400000,-5.430003)
(15.450000,-5.756031)
(15.500000,-6.085424)
(15.550000,-6.418173)
(15.600000,-6.754270)
(15.650000,-7.093705)
(15.700000,-7.436469)
(15.750000,-7.782552)
(15.800000,-8.131945)
(15.850000,-8.484639)
(15.900000,-8.840623)
(15.950000,-9.199888)
(16.000000,-9.562424)
};
\foreach \x/\y in {2.6138/-9.56242,10.7573/9.56242,16/-9.56242}
 {\fill[clay] (\x,\y) circle(2pt);}
\node[anchor=west] at (.18,15){error in pence};
\end{tikzpicture}

\small\textsc{Figure 1.} 31-year errors against yield in percent. Newton (dashed) and the real pair in the table (solid). Dots mark the three test yields.
\end{minipage}\end{center}
\begin{proof}
For $n=1$, $(1,0)$ gives the exact yield. For $2\le n\le15$ and $n=31$, Section~\ref{cert} supplies uniform upper bounds. To exclude a tolerance $q$, choose three increasing yields $r_i$ and write $x_i=1+r_i$ and $L_i=\ln(n/P_n(x_i))$. The $L_i$ increase strictly. At each test point $24000r_i>q$. Since $L_i>0$, a negative denominator gives $G(x_i)<1$, hence $E(x_i)<-24000r_i<-q$. For $n=31$ even the smallest test yield then gives an error greater than 627 pence.

For positive denominators define
\[
 l_i=\frac{L_i}{\ln(x_i+q/24000)},\qquad
 h_i=\frac{L_i}{\ln(x_i-q/24000)},\qquad
 t=\frac{L_2-L_1}{L_3-L_1}.
\]
To pass all three tests the line $\alpha-\beta L$ must meet each interval $[l_i,h_i]$ at $L_i$. Either of the following strict inequalities rules this out.
\[
 \mathrm{A}\quad (1-t)h_1+t h_3<l_2,\qquad
 \mathrm{B}\quad (1-t)l_1+t l_3>h_2 .
\]
This is the alternating-sign argument behind the classical de la Vall\'ee Poussin lower bound \cite[Ch.~10, Exercise~10.3]{tref}, applied to affine denominators. It avoids optimising the errors themselves.
\begin{center}
\begin{tabular}{@{}lrrrrc@{}}
\toprule
Term in years & $100r_1$ & $100r_2$ & $100r_3$ & $q$ & Test\\
\midrule
14 & 2.937865 & 11.41145 & 16 & 2.97517 & A\\
15 & 2.924553 & 11.387053 & 16 & 3.37591 & A\\
31 & 2.6138 & 10.7573 & 16 & 9.5624205 & A\\
16--30 and 32--65 & 3 & 11 & 16 & 3 & A\\
66--79 & 2 & 8 & 13 & 3 & A\\
80--99 & 8 & 12 & 16 & 3 & B\\
\bottomrule
\end{tabular}
\end{center}
Each row is a finite rational check using the logarithm enclosures below. Equivalently, shift the line through the two outer endpoints halfway towards the middle constraint. The resulting line strictly separates the intervals in alternating directions. The certificates store rational approximations to these lines and check all three strict signs.

\smallskip\noindent\emph{All remaining terms.}
For $n\ge100$ use $x_1=1.08$, $x_2=1.12$, $x_3=1.16$ and write $w=L_2$. From \eqref{price},
\[
 w\ge\ln12>2.4,\quad
 w-L_1\le\ln(3/2)<0.406,\quad
 L_3-w\ge\ln\big((4/3)(1-1.12^{-100})\big)>0.287 .
\]
Indeed, the differences are logarithms of consecutive price ratios. In the first ratio the factor $(1-1.08^{-n})/(1-1.12^{-n})$ is less than one. In the second, replacing $1-1.16^{-n}$ by one gives a lower bound.

At $q=3$ the three constraints on $d_i=\alpha-\beta L_i$ imply
\[
 d_1\ge12.974 L_1,\qquad d_2\le8.833w,\qquad d_3\ge6.732 L_3 .
\]
For instance $1.08+3/24000\le\exp(1/12.974)$. Subtraction bounds the same slope twice,
\[
 \frac{(12.974-8.833)w}{0.406}-12.974
 \le\beta\le
 \frac{(8.833-6.732)w}{0.287}-6.732.
\]
The left side is larger at $w=2.4$ and increases faster. This contradiction finishes the proof without assuming any monotonicity of $\mu_n$.
\end{proof}

\section{Certifying an entire interval}\label{cert}
The three tests give lower bounds. An upper bound requires control between all tested rates. Write $G=\exp(kL/d)$ with $d=a-cL$. For \eqref{rule} take $c=b/\ln10$, and for \eqref{real} take $(k,a,c)=(1,\alpha,\beta)$. A nonpositive numerator coefficient would give an estimated yield at most zero with a positive denominator. All the upper-bound witnesses have $a,k>0$, $c\ge0$ and $d>0$. As $L$ increases, $d$ is nonincreasing and $G$ increases. Put $J(x)=\sum_{j=1}^n jx^{-j}$. On $[u,v]\subset[1,1.16]$ set
\[
 s=\frac{kaG(u)J(v)}{vP_n(u)d(u)^2},\qquad
 S=\frac{kaG(v)J(u)}{uP_n(v)d(v)^2}.
\]
For $u\le x\le v$,
\begin{equation}\label{step}
 (s-1)(x-u)\le\frac{E(x)-E(u)}{24000}\le(S-1)(x-u),
\end{equation}
where the argument of $E$ here is gross yield. Indeed, the decrease of $P_n$ and $J$ bounds the increase of $L$ between $J(v)(x-u)/(vP_n(u))$ and $J(u)(x-u)/(uP_n(v))$. To see this, bound the decrease of each $x^{-j}$ by factoring the difference of powers, then apply the secant bounds for the logarithm. Now
\[
 \frac{kL(x)}{d(x)}-\frac{kL(u)}{d(u)}
 =\frac{ka(L(x)-L(u))}{d(x)d(u)}.
\]
The secant slopes of the exponential lie between its endpoint values. Combining these bounds gives \eqref{step}. Thus the two linear bounds need checking only at $u$ and $v$.

All endpoint comparisons use rational arithmetic. For $0\le z\le1$ the sum $\sum_{i=0}^{20}z^i/i!$ underestimates $\exp z$ by at most $2/20!$, since each successive omitted term is at most half the previous one. To enclose a logarithm, test its proposed endpoints by exponentiation, dividing the exponent by two or four when needed and taking the corresponding power afterwards. The inequalities reduce to integer comparisons after denominators are cleared. The chain of adjacent intervals checks both endpoints of the full range. Each segment begins where the preceding one ends. The price and weighted sum can be evaluated together by starting at $P_0=J_0=0$ and using
\[
 P_{j+1}=(1+P_j)/x,\qquad J_{j+1}=P_{j+1}+J_j/x.
\]
Here $J_j$ denotes the weighted sum stopped at payment $j$. Only integer arithmetic is needed to evaluate these recurrences at rational endpoints after denominators are cleared.

\begin{center}
\begin{tabular}{@{}lrlr@{}}
\toprule
31-year integer rule & Segments & Real-coefficient rule & Segments\\
\midrule
$(6,100,50)$ & 348 & 14 years & 403\\
$(6,99,48)$  & 59 & 15 years & 392\\
$(5,83,41)$  & 134 & 31 years & 325\\
\bottomrule
\end{tabular}
\end{center}
The same segment argument certifies $M\le3$ on the full interval $0\le r\le0.16$ for each of the twelve terms $2\le n\le13$, using 32 to 100 segments per term. The file \texttt{ShortTerms.csv} inside the companion Lean archive lists the exact pairs, segment counts and theorem names.

\section{The letter's two guarantees}
\subsection{A counterexample by integer powers}
The failure of the threepence guarantee can be seen independently of the interval proofs. Set $r=0.12141$, $x=1+r$ and $Q=31r/(1-x^{-31})$. Clearing denominators verifies
\[
 Q^{17}>10^{10},\qquad Q<10,\qquad 1.122^{20}<10.
\]
Consequently $10/17<m<1$ and $6m/(100-50m)>1/20$. The quoted yield exceeds $12.2\%$, so the overstatement exceeds $24000(0.122-0.12141)=14.16$ pence.

\begin{center}\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=.765cm,y=.078cm,every node/.style={font=\small}]
\fill[sea!13] (0,-3) rectangle (16,3);
\foreach \y in {-3,3}{\draw[dashed,gray] (0,\y) node[left]{$\y$}--(16,\y);}
\draw[gray] (0,-16)--(0,18) (0,0)--(16,0);
\foreach \x in {0,2,...,16}{\draw[gray] (\x,-16)--(\x,-17) node[below]{\x};}
\draw[sea,very thick] plot coordinates {
(0.000000,0.000000)
(0.050000,-0.474518)
(0.100000,-0.938135)
(0.150000,-1.390941)
(0.200000,-1.833031)
(0.250000,-2.264496)
(0.300000,-2.685428)
(0.350000,-3.095922)
(0.400000,-3.496069)
(0.450000,-3.885962)
(0.500000,-4.265694)
(0.550000,-4.635359)
(0.600000,-4.995048)
(0.650000,-5.344856)
(0.700000,-5.684876)
(0.750000,-6.015199)
(0.800000,-6.335921)
(0.850000,-6.647132)
(0.900000,-6.948928)
(0.950000,-7.241400)
(1.000000,-7.524643)
(1.050000,-7.798748)
(1.100000,-8.063809)
(1.150000,-8.319919)
(1.200000,-8.567172)
(1.250000,-8.805659)
(1.300000,-9.035473)
(1.350000,-9.256708)
(1.400000,-9.469456)
(1.450000,-9.673809)
(1.500000,-9.869861)
(1.550000,-10.057703)
(1.600000,-10.237428)
(1.650000,-10.409127)
(1.700000,-10.572894)
(1.750000,-10.728819)
(1.800000,-10.876994)
(1.850000,-11.017512)
(1.900000,-11.150464)
(1.950000,-11.275940)
(2.000000,-11.394032)
(2.050000,-11.504832)
(2.100000,-11.608429)
(2.150000,-11.704915)
(2.200000,-11.794379)
(2.250000,-11.876913)
(2.300000,-11.952605)
(2.350000,-12.021546)
(2.400000,-12.083826)
(2.450000,-12.139533)
(2.500000,-12.188757)
(2.550000,-12.231587)
(2.600000,-12.268111)
(2.650000,-12.298417)
(2.700000,-12.322595)
(2.750000,-12.340731)
(2.800000,-12.352912)
(2.850000,-12.359228)
(2.900000,-12.359764)
(2.950000,-12.354607)
(3.000000,-12.343843)
(3.050000,-12.327560)
(3.100000,-12.305842)
(3.150000,-12.278774)
(3.200000,-12.246444)
(3.250000,-12.208934)
(3.300000,-12.166330)
(3.350000,-12.118716)
(3.400000,-12.066176)
(3.450000,-12.008793)
(3.500000,-11.946650)
(3.550000,-11.879831)
(3.600000,-11.808418)
(3.650000,-11.732493)
(3.700000,-11.652137)
(3.750000,-11.567432)
(3.800000,-11.478460)
(3.850000,-11.385300)
(3.900000,-11.288033)
(3.950000,-11.186739)
(4.000000,-11.081497)
(4.050000,-10.972386)
(4.100000,-10.859485)
(4.150000,-10.742872)
(4.200000,-10.622626)
(4.250000,-10.498822)
(4.300000,-10.371540)
(4.350000,-10.240854)
(4.400000,-10.106841)
(4.450000,-9.969577)
(4.500000,-9.829137)
(4.550000,-9.685596)
(4.600000,-9.539029)
(4.650000,-9.389509)
(4.700000,-9.237110)
(4.750000,-9.081905)
(4.800000,-8.923966)
(4.850000,-8.763367)
(4.900000,-8.600177)
(4.950000,-8.434470)
(5.000000,-8.266315)
(5.050000,-8.095783)
(5.100000,-7.922944)
(5.150000,-7.747867)
(5.200000,-7.570621)
(5.250000,-7.391274)
(5.300000,-7.209895)
(5.350000,-7.026550)
(5.400000,-6.841308)
(5.450000,-6.654234)
(5.500000,-6.465394)
(5.550000,-6.274855)
(5.600000,-6.082680)
(5.650000,-5.888936)
(5.700000,-5.693684)
(5.750000,-5.496990)
(5.800000,-5.298917)
(5.850000,-5.099526)
(5.900000,-4.898880)
(5.950000,-4.697041)
(6.000000,-4.494070)
(6.050000,-4.290026)
(6.100000,-4.084972)
(6.150000,-3.878964)
(6.200000,-3.672064)
(6.250000,-3.464330)
(6.300000,-3.255819)
(6.350000,-3.046589)
(6.400000,-2.836697)
(6.450000,-2.626200)
(6.500000,-2.415154)
(6.550000,-2.203613)
(6.600000,-1.991635)
(6.650000,-1.779271)
(6.700000,-1.566578)
(6.750000,-1.353608)
(6.800000,-1.140414)
(6.850000,-0.927048)
(6.900000,-0.713563)
(6.950000,-0.500010)
(7.000000,-0.286440)
(7.050000,-0.072903)
(7.100000,0.140551)
(7.150000,0.353872)
(7.200000,0.567012)
(7.250000,0.779921)
(7.300000,0.992553)
(7.350000,1.204860)
(7.400000,1.416796)
(7.450000,1.628312)
(7.500000,1.839365)
(7.550000,2.049909)
(7.600000,2.259898)
(7.650000,2.469288)
(7.700000,2.678037)
(7.750000,2.886099)
(7.800000,3.093433)
(7.850000,3.299996)
(7.900000,3.505747)
(7.950000,3.710643)
(8.000000,3.914645)
(8.050000,4.117712)
(8.100000,4.319803)
(8.150000,4.520881)
(8.200000,4.720905)
(8.250000,4.919838)
(8.300000,5.117641)
(8.350000,5.314278)
(8.400000,5.509710)
(8.450000,5.703903)
(8.500000,5.896820)
(8.550000,6.088425)
(8.600000,6.278684)
(8.650000,6.467562)
(8.700000,6.655024)
(8.750000,6.841039)
(8.800000,7.025571)
(8.850000,7.208590)
(8.900000,7.390062)
(8.950000,7.569956)
(9.000000,7.748240)
(9.050000,7.924885)
(9.100000,8.099860)
(9.150000,8.273134)
(9.200000,8.444679)
(9.250000,8.614465)
(9.300000,8.782465)
(9.350000,8.948650)
(9.400000,9.112992)
(9.450000,9.275465)
(9.500000,9.436041)
(9.550000,9.594695)
(9.600000,9.751401)
(9.650000,9.906133)
(9.700000,10.058867)
(9.750000,10.209577)
(9.800000,10.358240)
(9.850000,10.504833)
(9.900000,10.649331)
(9.950000,10.791713)
(10.000000,10.931956)
(10.050000,11.070037)
(10.100000,11.205936)
(10.150000,11.339631)
(10.200000,11.471102)
(10.250000,11.600328)
(10.300000,11.727289)
(10.350000,11.851966)
(10.400000,11.974339)
(10.450000,12.094391)
(10.500000,12.212103)
(10.550000,12.327456)
(10.600000,12.440433)
(10.650000,12.551018)
(10.700000,12.659193)
(10.750000,12.764942)
(10.800000,12.868249)
(10.850000,12.969099)
(10.900000,13.067475)
(10.950000,13.163364)
(11.000000,13.256751)
(11.050000,13.347622)
(11.100000,13.435962)
(11.150000,13.521760)
(11.200000,13.605000)
(11.250000,13.685672)
(11.300000,13.763761)
(11.350000,13.839258)
(11.400000,13.912149)
(11.450000,13.982424)
(11.500000,14.050071)
(11.550000,14.115080)
(11.600000,14.177441)
(11.650000,14.237144)
(11.700000,14.294179)
(11.750000,14.348537)
(11.800000,14.400209)
(11.850000,14.449186)
(11.900000,14.495460)
(11.950000,14.539024)
(12.000000,14.579868)
(12.050000,14.617987)
(12.100000,14.653373)
(12.150000,14.686018)
(12.200000,14.715918)
(12.250000,14.743065)
(12.300000,14.767454)
(12.350000,14.789079)
(12.400000,14.807936)
(12.450000,14.824018)
(12.500000,14.837322)
(12.550000,14.847843)
(12.600000,14.855577)
(12.650000,14.860519)
(12.700000,14.862668)
(12.750000,14.862019)
(12.800000,14.858569)
(12.850000,14.852316)
(12.900000,14.843257)
(12.950000,14.831391)
(13.000000,14.816714)
(13.050000,14.799226)
(13.100000,14.778925)
(13.150000,14.755810)
(13.200000,14.729880)
(13.250000,14.701134)
(13.300000,14.669573)
(13.350000,14.635195)
(13.400000,14.598002)
(13.450000,14.557992)
(13.500000,14.515168)
(13.550000,14.469529)
(13.600000,14.421078)
(13.650000,14.369814)
(13.700000,14.315740)
(13.750000,14.258857)
(13.800000,14.199167)
(13.850000,14.136673)
(13.900000,14.071377)
(13.950000,14.003281)
(14.000000,13.932388)
(14.050000,13.858702)
(14.100000,13.782225)
(14.150000,13.702961)
(14.200000,13.620914)
(14.250000,13.536087)
(14.300000,13.448485)
(14.350000,13.358112)
(14.400000,13.264972)
(14.450000,13.169070)
(14.500000,13.070411)
(14.550000,12.969000)
(14.600000,12.864842)
(14.650000,12.757942)
(14.700000,12.648306)
(14.750000,12.535940)
(14.800000,12.420849)
(14.850000,12.303041)
(14.900000,12.182520)
(14.950000,12.059294)
(15.000000,11.933369)
(15.050000,11.804752)
(15.100000,11.673450)
(15.150000,11.539470)
(15.200000,11.402819)
(15.250000,11.263505)
(15.300000,11.121536)
(15.350000,10.976919)
(15.400000,10.829661)
(15.450000,10.679772)
(15.500000,10.527259)
(15.550000,10.372130)
(15.600000,10.214395)
(15.650000,10.054062)
(15.700000,9.891139)
(15.750000,9.725635)
(15.800000,9.557560)
(15.850000,9.386923)
(15.900000,9.213733)
(15.950000,9.038000)
(16.000000,8.859732)
};
\fill[clay] (2.87964,-12.36024) circle(1.7pt) node[right,yshift=-5pt]{$-12.36$};
\fill[clay] (12.7134,14.86277) circle(1.7pt) node[above]{$+14.86$};
\node[anchor=west] at (0,13){error in pence};
\end{tikzpicture}

\small\textsc{Figure 2.} Newton's signed error against yield in percent. The shaded band marks Newton's more generous tolerance of threepence in either direction.
\end{minipage}\end{center}
\subsection{Where the rule works}
For Newton's rule, $|E|\le3$ holds exactly on $[0,r_1]\cup[r_2,r_3]$ within the stated range, where
\[
 \begin{array}{rcl}
 0.33820\% &\le r_1\le&0.33821\%,\\
 6.36111\% &\le r_2\le&6.36112\%,\\
 7.77744\% &\le r_3\le&7.77745\%.
 \end{array}
\]
The four regions outside these three short brackets are certified by \eqref{step}. Within each bracket, applying the same bounds to subintervals proves strict decrease, increase and increase, respectively. Continuity and the endpoint signs give the unique crossings of $-3,-3,+3$. The minimum signed error lies between $-12.36024$ and $-12.36023$ pence, as follows from the global lower bound and evaluation at $2.8796425\%$.

Newton illustrated his rule with $A=\pounds1200$, $B=\pounds100$. Its true yield lies between $7.429780888\%$ and $7.429780889\%$, inside the second interval. The formula overstates the return by just $1.54283$ to $1.54284$ pence. There is a separate discrepancy in the example. The quotient $2.47308/79.39100$ is between $0.03115063$ and $0.03115064$, whereas the letter gives $0.03111$. The final quotation of \pounds7 8s 7d is less than $0.148$ penny below the true annual interest per \pounds100.

\subsection{The two-shilling rule}
For high rates Newton substitutes $1/p$ for $r$, mentioning 16 or 18 percent and a price condition read as $p<6$ \cite{r1,r3}. For $r>0$ the error in shillings per \pounds100 is
\[
 H(r)=2000(1/p-r)=\frac{2000r}{(1+r)^{31}-1}
     =\frac{2000}{\sum_{j=0}^{30}(1+r)^j}.
\]
The denominator increases strictly. Setting it equal to 1000 gives a unique cutoff $r_*$, with $H\le2$ exactly when $r\ge r_*$, equivalently $p\le p_*$, where
\[
 18.325394\%<r_*<18.325395\%,\qquad 5.42729206<p_*<5.42729236 .
\]
Whiteside's estimate of about \pounds0.16 per \pounds100 already indicates a problem with this second rule \cite[pp.~566--567]{r3}. It fits 16\%, where the error is between \pounds0.16229 and \pounds0.16230 and $p>6$. At $p=6$ the error is about $2.913$ shillings.

The miss is modest. At 18\% the error is between $2.14059$ and $2.14060$ shillings, which rounds to two shillings. At 18.1\% the price is below six annual payments and the rate exceeds either proposed threshold. The excess over two shillings is only $1.156$ to $1.157$ pence.

\section{Which rule did Hawawini and Vora attribute to Newton?}
Hawawini and Vora's 1981 working paper \cite[eq.~(3)]{wp} and later appendix \cite[1A.1]{r5} print a general formula under Newton's name. At 31 payments its denominator in \eqref{rule} is $96-15m/c$, with $c=0.4342945$. The letter has $100-50m$. Hawawini and Vora credit Brief with correcting the attribution from John Newton to Isaac \cite[n.~1]{r5}. The two versions of the formula differ substantially.

\subsection{Why the reconstruction looks plausible}
Set $u=\ln x$. Work formally through degree two in $u$. As $\sum_{j=1}^{31}j=496$ and $\sum_{j=1}^{31}j^2=10416$, the average of $e^{-ju}$ has terms $1-16u+168u^2$. Its negative logarithm gives $L=16u-40u^2$ through the same degree. For $L-u(\alpha-\beta L)$ to vanish through degree two requires
\[
             16-\alpha=0,\qquad -40+16\beta=0 .
\]
Thus the local $[1/1]$ Pad\'e approximation to the inverse is $u\simeq L/(16-2.5L)$. Replacing $c$ by $1/\ln10$ in the reconstruction gives precisely this expression. At 16\% its signed error is between $-381.721$ and $-381.718$ pence. De Morgan's observation about trading accuracy at low rates for accuracy at high rates \cite[p.~65]{r4} comes into focus when the pairs are written in the same units. The local pair is $(16,2.5)$, Newton's is approximately $(16.667,3.619)$ and the certified near-minimax pair for 31 years is approximately $(16.564,3.526)$.

\subsection{The same purchase under three rules}
De Morgan \cite[pp.~64--66]{r4} reconstructed coefficients close to 96 and 34.5 and also proposed his own approximation. Write $t=10m/(32c)$ and $h=\ln(1+\widehat r)$. His own present-value formula and the version in the later appendix become
\[
 h_D=\frac L{32}\left(1+\frac{1}{1-t}-\frac{t^3(1+t)}{20(1-t)^2}\right),
 \qquad h_V=\frac{6L}{96-15m/c}.
\]
The following signed errors use the exact annuity price in each column. The entries are in old pence per \pounds100, rounded to two decimals.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Source & $5\%$ & $13\%$\\
\midrule
Newton, letter to Collins & $-8.27$ & $+14.82$\\
De Morgan, p.~65 & $+0.25$ & $+16.23$\\
Hawawini and Vora, Appendix 1A.1 & $-17.02$ & $-229.73$\\
\bottomrule
\end{tabular}
\end{center}
At 13\%, applying the later reconstruction in place of Newton's formula changes an overestimate of about 15 pence into an underestimate of about 230. Neither later source promises threepence for its own expression.

The smaller error can matter to a buyer. If the required yield is $13.05\%$, Newton's quote clears it at a true yield of $13\%$. With annual payments of \pounds100, the price then exceeds the buyer's limit by between \pounds2.64 and \pounds2.65. This is a hypothetical decision. The 1670 letter predates Newton's appointment as Warden of the Mint in 1696 \cite{r6}. No Treasury or insurance transaction using this shortcut has been identified in the records examined.

\subsection{What the classifications establish}
Newton's example falls within a narrow interval of success. Could other integers have secured threepence over the full interval? With numerator 6, even the second-best pair increases the worst error. Varying the numerator reduces the worst error to at most 11.86 pence at height 83. Even real coefficients leave an error above nine pence at some yield for a 31-year annuity. The decisive variable is the term. At fourteen years the best uniform error falls just below threepence. At fifteen the best error exceeds the limit. For every longer term, each pair of fixed coefficients in \eqref{real} also fails the threepence test.

\noindent\begin{minipage}{\linewidth}\section*{Reproducing the results}

The companion archive contains the proofs, numerical certificates, \texttt{ShortTerms.csv} and replay instructions for Lean and Mathlib 4.37.1.
\begin{center}
\small\url{https://doi.org/10.5281/zenodo.25693371}\\
\nolinkurl{Newtons_Annuity_Error_Bounds_Are_Provably_False_Lean.zip}
\end{center}
\noindent All 77 modules compile without \texttt{sorry}, custom axioms or \texttt{native\_decide}. Across 99 reports the only axiom dependencies are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The proofs take the transcribed formulas as their starting point.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Question & Lean declaration or file\\
\midrule
Which pair wins for $k=6$? & \texttt{Annuity.uniqueBest}\\
What height permits improvement? & \texttt{Annuity.sharpHeight}\\
Which terms admit threepence? & \texttt{Term.threshold}\\
What happens at 14 and 15? & \texttt{Term.fourteen}, \texttt{Term.fifteen}\\
What is the best 31-year error? & \texttt{Annuity.minimax31}\\
Where does Newton meet threepence? & \texttt{Windows.windows}\\
When does the second rule work? & \texttt{Collins.high\_limit}, \texttt{Collins.practical}\\
Which later formulas were evaluated? & \texttt{Later.lean}\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}\par\smallskip\noindent\footnotesize\textbf{Use of AI tools.}
This paper was prepared with AI assistance, using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. The author has reviewed the content and takes full responsibility for it.

\end{document}